\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=6.25in,textheight=8.85in,centering,headsep=16pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[pdfencoding=auto,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{
  pdftitle={A binary axis in the square test for arithmetic tensor geometry},
  pdfsubject={Mathematics},
  pdfauthor={Kevin Cui},pdflang={en-US},pdfdisplaydoctitle=true
}
\allowdisplaybreaks[1]
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{plain}

\numberwithin{equation}{section}
\title[A binary axis in the square test]%
  {A binary axis in the square test for arithmetic tensor geometry}
\author{Kevin Cui}
\date{January 3, 2027}
\thanks{Revised from working paper P02, version 1.0 (December 27, 2026), archived at \href{https://github.com/nfz/math/tree/cb4f231/papers/atg-binary-axis-square-test}{GitHub} (repository concept DOI \href{https://doi.org/10.5281/zenodo.25680005}{10.5281/zenodo.25680005}).}
\makeatletter
\renewcommand{\@settitle}{\begingroup\centering
  \large\bfseries\@title\par\endgroup}
\g@addto@macro\@maketitle{\vskip-13pt}
\renewcommand{\@setauthors}{\begingroup\centering\small\normalfont\authors\par\endgroup}
\makeatother
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\one}{\mathbf 1}
\newcommand{\D}{\Delta}
\begin{document}
\begin{abstract}
A horizontal wire with two states crosses a vertical wire with $v$ states.
We prove that every rational perturbation of the identity reducing to the
identity at a prime retains the full geometric value of the two wires
for every translation-invariant preflat. This settles the binary case
of Eto's square test for all four classes in its statement. The proof
assigns a value to a long row after deducting the vertical wires.
Stacking rows gives a product inequality, and copying a common label
from the two ends gives a sum inequality for invariant subspaces.
Symmetric quotients of an ordered sequence of operators then produce
a concave sequence. A finite version bounds the loss using the number
of defined iterates in each direction.
\end{abstract}
\maketitle
\markboth{Kevin Cui}{A binary axis in the square test}

\section{The crossing}

Two independent wires of dimensions $h$ and $v$ have geometric value
$2\alpha\log h+2\beta\log v$ when their lengths are $2\alpha$ and
$2\beta$. We use logarithms to base two, so that a wire with two states
has value equal to its length. At an intersection, a linear operator
may mix the states carried by the wires. The question is when the
resulting four-leg tensor still has the value of both wires.

For positive integers $h,v$ let $H=\Q^h$ and $V=\Q^v$ with their standard bases. For
$U\in\End(H\otimes V)$ use the convention
\[
 T(U)_{a b c d}=U_{cd,ab}.
\]
The first two legs are inputs. For linearly independent unit vectors
$e,f\in\R^2$, fix the placement
\[
 y_{\alpha,\beta}=(-\alpha e,-\beta f,\alpha e,\beta f),
 \qquad \alpha,\beta>0.
\]
We abbreviate $F(T(U);y_{\alpha,\beta})$ to $F(U;y_{\alpha,\beta})$.
In the square test of Eto \cite[Problem~7.13]{Eto}, $e,f$ are the coordinate
vectors, $\alpha=\beta=1$, $h=v=q$ and $X_q=T(I_{q^2})$.
The question asks for equality with $4\log q$ whenever the tensor is
integral and congruent to $X_q$ modulo two.

\begin{mainthm}
Suppose $h=2$, $v\ge 1$ and all entries of $U$ belong to
$\Z_{(p)}$ for some prime $p$, where denominators in $\Z_{(p)}$ are
prime to $p$. If $U\equiv I_{2v}\pmod p$, then every
translation-invariant preflat satisfies
\begin{equation}\label{eq:main}
 F(U;y_{\alpha,\beta})=2\alpha+2\beta\log v .
\end{equation}
The same assertion holds with the roles of the axes exchanged.
In particular, if $q=2$, the answer to the square test is affirmative
for each of its four classes.
\end{mainthm}

The geometric hypotheses are listed in Section~\ref{sec:preflat}.
Translation invariance is the only invariance under motions that we
use. All algebraic operations take place over $\Q$. The prime supplies
a sequence of invertible operators through $U$. Theorem~\ref{thm:chain}
gives the result for any such two-sided sequence, together with an
estimate for a finite sequence.

For modular flats, the value $4$ for the test tensor $W'_2$ was already
established in \cite[Theorem~7.11]{Eto}, and diagonal-support perturbations
were treated in \cite[Theorem~7.8]{Eto}. As noted in \cite[\S8.4]{Eto},
an affirmative answer to the square test does not by itself resolve
Questions~L or~M. Our argument settles the full binary-axis case for
every translation-invariant preflat by assembling translated copies on a
grid (a geometric device also used in \cite[Appendix~D]{Eto}) and tracking
an alternating inversion and partial-transpose recurrence analogous to
inversion-relation iterations in vertex models.

The main difficulty is visible already at $v=2$. If a perturbation
has entries outside the support of $X_2$, the two horizontal endpoints
need no longer carry a common state. We concatenate copies horizontally.
A common invariant subspace for all the vertical matrix coefficients
then provides a branch label at the two ends of the row. The cost of
giving every vertical leg this label is bounded independently of row
length. We will obtain the required invariant subspaces by stacking
rows in a prescribed order.

\section{Placed tensors and local selection}\label{sec:preflat}

A placed tensor is a rational array with finitely many indices, each
having a finite nonempty alphabet and a position in the plane. Following
\cite[Definitions~3.1 and 3.2]{Eto}, we use the following laws for a
preflat $F$, expressed in binary units.
\begin{enumerate}
\item The value is real, with value zero on the zero tensor. Applying a
rational linear map to each leg cannot increase the value of a nonzero
output.
\item On nonzero inputs the value is additive under tensor product
with corresponding legs paired. Regrouping legs at the same position,
reindexing them and inserting trivial legs leave the value unchanged.
\item For two sites $P,Q$ the tensor $\sum_{i=1}^2 e_i\otimes e_i$
has value $|P-Q|$, the Euclidean distance.
\end{enumerate}
We further assume $F(T;y+c)=F(T;y)$ for a common translation $c$.
Every flat has this property by \cite[Theorem~A.11(c)]{Eto}.
The additional flat law bounds the value of a nonzero entrywise sum by
the larger summand value plus the value of a common binary label at
all legs, for two nonzero summands of the same format. Our argument
uses translation invariance directly. By \cite[Proposition~3.10]{Eto},
the other three classes in Problem~7.13 are contained in the flats on
nonzero rational inputs, after normalization.

A simple nonzero tensor has value zero by local equivalence with the
one-entry tensor and additivity. Extracting any nonzero entry gives
$F\ge 0$. At a single site all legs can be grouped, so every nonzero
tensor there has value zero. Products of tensors on arbitrary sets of
sites have additive value by padding with trivial legs, even if some
sites coincide. We suppress the positions in $F$ when they are fixed.

For a nonempty set of sites $S$, write
\[
 \D_d(S)=\sum_{i=1}^d\bigotimes_{P\in S}e_i,\qquad
 w(S)=F(\D_2(S)).
\]
We have $F(\D_d(S))=w(S)\log d$. Indeed, $d\mapsto F(\D_d(S))$
is nondecreasing by restriction and turns products into sums.
Comparing $d^n$ with $2^{\lfloor n\log d\rfloor}$ and
$2^{\lceil n\log d\rceil}$ proves the formula. In particular a
$d$-dimensional wire from $P$ to $Q$ costs $|P-Q|\log d$.
Contracting a leg at $P$ against one end of such a wire moves it to $Q$.
Preparing $T(U)$ at the origin and moving its four legs gives
\begin{equation}\label{eq:star}
 F(U;y_{\alpha,\beta})\le 2\alpha\log h+2\beta\log v
 \qquad (U\ne 0).
\end{equation}

\begin{lemma}[Selecting a level]\label{lem:select}
Suppose an integer weight on the support of $T$ is a sum of integer-valued
functions of the local indices at the sites in $S$. If $a,b$ are integers and the values lie in
$[a,b]\cap\Z$, keeping just one level, with nonzero result $T'$, gives
\[
 F(T')\le F(T)+w(S)\log(b-a+1).
\]
Keeping the minimum level costs nothing.
\end{lemma}
\begin{proof}
For $t\in\Q\setminus\{0\}$ multiply each local coordinate by $t$ to
the power of its local weight. Negative powers are allowed here.
After multiplication by $t^{-a}$ the
result is a polynomial of degree at most $b-a$. A coefficient can be
interpolated from $b-a+1$ distinct nonzero rational parameters. To
sum the images, attach $\D_{b-a+1}(S)$, choose the maps according to
its common index, put the interpolation coefficient at one site and
sum out the indices. This implements the interpolation by local linear
maps. For the minimum, take $n$ copies with the sum of the weights.
The minimum part is $(T')^{\otimes n}$ and the extra cost is at most
$w(S)\log(n(b-a)+1)$. Divide by $n$ and let $n$ tend to infinity.
\end{proof}

\section{Sharing a branch along a row}\label{sec:label}

We need an upper bound on $w(S)$ and a lower bound for a direct sum.
Both follow by short arguments specific to the placement. These are
versions of the shared-label and direct-sum estimates in
\cite[Theorems~3.4 and 3.5(a), Appendix~A]{Eto}.

\begin{lemma}[A cycle of wires]\label{lem:cycle}
If $r\ge 3$ distinct sites form a closed polygonal path of length $P$,
then $w(S)\le P/2$ for the set of its vertices.
\end{lemma}
\begin{proof}
Put a wire of dimension $D$ on each edge, with independent indices
$x_0,\dots,x_{r-1}$ in $\{0,\dots,D-1\}$ in cyclic order. At each
vertex the indices of the two incident edges are available together.
Consequently the following expression is a sum of local weights,
including the last term at the closing vertex,
\[
 (r-1)\sum_{i=1}^{r-1}(x_i-x_{i-1})^2-(x_{r-1}-x_0)^2 .
\]
Cauchy--Schwarz gives minimum zero, attained exactly on arithmetic
progressions. Lemma~\ref{lem:select} keeps them at no extra cost.
Each incident pair determines the whole progression, including at
the closing vertex where it determines the two extremes. Local
reindexing thus gives a common label of size $M_D$, the number of
these progressions. For fixed $r$ one has
\[
 \lfloor D/2\rfloor\lfloor D/(2r)\rfloor\le M_D\le D^2,
\]
by taking a small nonnegative first term and common difference for
the lower bound. Hence $w(S)\log M_D\le P\log D$. Letting $D$ grow
proves the lemma.
\end{proof}

\begin{lemma}[Copying from two sites]\label{lem:copy}
Let $S$ consist of sites $P,Q$ at distance $L>0$ and $m$ further
sites. Suppose the coordinates of a nonzero tensor $T$ at $P,Q$
carry the same binary label on its support. All other coordinates
and all coefficients may depend on this label. Write $\hat T$
for $T$ with a copy of that label appended at each further site. Then
\begin{equation}\label{eq:copy}
 F(\hat T)\le F(T)+w(S)-L .
\end{equation}
\end{lemma}
\begin{proof}
In $T^{\otimes n}$ combine the $n$ binary labels into a number
$h\in\{0,\dots,D-1\}$, $D=2^n$. Attach independent all-ones vectors of
dimension $D$ at every site, with indices $u$ at $P$, $v'$ at $Q$
and $z_1,\dots,z_m$ at the other sites. They have zero cost.
Select the level
\[
 u-v'-mh+\sum_{i=1}^m z_i=0 .
\]
The left side is a sum of local weights in
$[-(m+1)D,(m+1)D]$. On this level we have
\[
 -mh^2+2hu-2hv'+\sum_{i=1}^m z_i^2
    =\sum_{i=1}^m(z_i-h)^2 .
\]
The left side again splits into local weights, since both $P$ and $Q$
know $h$. Its minimum keeps exactly $z_i=h$ for all $i$ and
$u=v'$. Each value of the common index $u=v'$ occurs once with
every surviving original entry. Thus the output is
$\hat T^{\otimes n}$ times an independent $D$-dimensional wire
between $P$ and $Q$. Lemma~\ref{lem:select} gives
\[
 nF(\hat T)+nL
   \le nF(T)+w(S)\log\bigl(2(m+1)D+1\bigr).
\]
Keeping $S$ fixed, divide by $n$ and take the limit.
\end{proof}

\begin{lemma}[Two summands]\label{lem:sum}
Let $D_0,D_1$ be nonzero tensors on $S$ with the same alphabets away
from $P,Q$. Form $T$ by using disjoint blocks for the two summands
only at $P,Q$, leaving their other alphabets shared. Then
\[
 2^{(F(T)+w(S)-L)/L}\ge
      2^{F(D_0)/L}+2^{F(D_1)/L}.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:copy}, it suffices to give the lower bound for
$2^{F(\hat T)/L}$. Now every site can distinguish the two
summands. In $\hat T^{\otimes n}$ retain the branch words with
exactly $k$ occurrences of zero. Each site can use the word to
permute its coordinates into the same order, keeping the word as
a separate label. This gives
\[
 D_0^{\otimes k}\otimes D_1^{\otimes(n-k)}
 \otimes\D_M(S),\qquad M=\binom nk .
\]
Erasing the label everywhere except at $P,Q$ leaves a wire.
Writing $a_i=2^{F(D_i)/L}$ gives
$2^{nF(\hat T)/L}\ge\binom nk a_0^k a_1^{n-k}$ for each $k$.
Summation yields $(n+1)2^{nF(\hat T)/L}\ge(a_0+a_1)^n$.
Take $n$th roots and pass to the limit.
\end{proof}

\section{A value for a long row}\label{sec:row}

Fix $e,f,\alpha,V$ and allow the horizontal space $H$ to vary.
Throughout this section $A\in\End(H\otimes V)$ is invertible.
Form $R_{g,b}(A)$ from $g\ge1$ copies at half-lengths $\alpha,b$,
with centers at $(2i-1)\alpha e$, $1\le i\le g$. Contract horizontal
neighbors where their legs meet. The endpoints are $0$ and $2g\alpha e$.
Each vertical pair remains separate, at $(2i-1)\alpha e\pm bf$.
On $H\otimes V^{\otimes g}$ the resulting operator is
$A_{0g}\cdots A_{01}$, where the first register is numbered zero.
It is invertible.

Put $L_g=2g\alpha$, write $S_{g,b}$ for this set of $2g+2$ sites
and set $w_{g,b}=w(S_{g,b})$. Erasing labels except at the two
endpoints gives the lower bound below. For the upper bound traverse
the upper row of sites from left to right, the right endpoint, the
lower row from right to left, and the left endpoint. The perimeter
is at most $4(g-1)\alpha+4(\alpha+b)$ by the triangle inequality.
Lemma~\ref{lem:cycle} gives
\begin{equation}\label{eq:width}
 L_g\le w_{g,b}\le L_g+2b .
\end{equation}

Define
\begin{equation}\label{eq:rate}
 c_{g,b}(A)=F(R_{g,b}(A))-2gb\log v,\qquad
 \Phi_b(A)=\inf_{g\ge1} 2^{c_{g,b}(A)/L_g},\qquad
 \Phi(A)=\inf_{b>0}\Phi_b(A).
\end{equation}
At every fixed $b$, the infimum defining $\Phi_b$ is a limit as
$g\to\infty$. Indeed, concatenating translated rows by a single
horizontal contraction makes $c_{g,b}$ subadditive in $g$.
It is bounded below by $-2gb\log v$. Writing $g=qk+r$ with
$0\le r<k$, subadditivity gives
$c_{g,b}\le q c_{k,b}+c_{r,b}$ with $c_{0,b}=0$. This proves the limit
by first holding $k$ fixed and then taking its infimum.

For $A$ on $H\otimes V$ and $B$ on $K\otimes V$, their ordered
product $B*A$ acts on $K\otimes H\otimes V$ by applying $A$ first
and $B$ second, both on the same $V$. Using the vertical matrix units
$E_{ij}$, this reads
\[
 A=\sum_{i,j} A_{ij}\otimes E_{ij},\qquad
 (B*A)_{ij}=\sum_k B_{ik}\otimes A_{kj}.
\]
We call a subspace of $H$ invariant if it is invariant under every
$A_{ij}$. Such a subspace $H_0$ gives a restriction $D$ and a
quotient $E$ on horizontal spaces $H_0$ and $H/H_0$. Both operators
are invertible, since $A$ maps $H_0\otimes V$ onto itself.

\begin{proposition}\label{prop:phi}
Let $\one$ have a one-dimensional horizontal space and act as $I_V$.
Then $\Phi(\one)=1$ and
\begin{align}
 0\le\Phi(A)&\le 2^{(F(A;y_{\alpha,b})-2b\log v)/(2\alpha)}
 \le h ,\label{eq:cap}\\
 \Phi(B*A)&\le\Phi(B)\Phi(A),\label{eq:times}\\
 \Phi(A)&\ge\Phi(D)+\Phi(E)\label{eq:plus}
\end{align}
where the last inequality assumes $0<\dim H_0<h$.
\end{proposition}
\begin{proof}
The row of $\one$ consists of $g$ vertical wires. For \eqref{eq:cap}
use $g=1$, translation invariance and \eqref{eq:star}.

Translate the row $R_{g,b}(A)$ by $-cf$ and $R_{g,c}(B)$ by $bf$.
The intermediate vertical legs coincide and can be contracted.
Move both horizontal ends of each row to the corresponding ends
on the axis $\R e$ and group them there. The new row is
$R_{g,b+c}(B*A)$. In the product of the two rows one may commute
a $B$ at one column past an $A$ at a different column, since those
two operators use disjoint registers. At a common column their order
is fixed. This gives
\[
 c_{g,b+c}(B*A)\le c_{g,b}(A)+c_{g,c}(B)
            +2c\log\dim H+2b\log\dim K.
\]
The last two terms are independent of $g$. Divide by $L_g$ and take
$g\to\infty$ at fixed $b,c$ to obtain
$\Phi(B*A)\le\Phi_{b+c}(B*A)\le\Phi_b(A)\Phi_c(B)$.
Independent infima over $b,c$ give \eqref{eq:times}.

Choose a rational basis adapted to $H_0$. For any list of vertical
input and output indices the horizontal matrix of the row is the word
$A_{i_gj_g}\cdots A_{i_1j_1}$. It is upper block triangular and its
diagonal blocks are the corresponding words in $D$ and $E$.
Give the first block weight one at the output and minus one at the
input, with the complementary block of weight zero at both ends.
All occupied entries have total weight zero or one. The minimum
keeps the two diagonal blocks for every word simultaneously.
By Lemma~\ref{lem:select} the resulting tensor has value at most
$F(R_{g,b}(A))$. Its branch is visible at the two horizontal ends.

Apply Lemma~\ref{lem:sum}, subtract the vertical cost in each
exponent and use \eqref{eq:width} to get
\[
 2^{(c_{g,b}(A)+2b)/L_g}
       \ge 2^{c_{g,b}(D)/L_g}+2^{c_{g,b}(E)/L_g}.
\]
All selections and powers used so far are at fixed $g,b$.
Now let $g\to\infty$ at fixed $b$. The result is
$\Phi_b(A)\ge\Phi_b(D)+\Phi_b(E)\ge\Phi(D)+\Phi(E)$.
Taking the infimum over $b$ proves \eqref{eq:plus}.
\end{proof}

\section{The binary recurrence}\label{sec:binary}

Take $H=\Q^2$, with basis $x,y$. Write an operator as a two-by-two
matrix of endomorphisms of $V$. The partial transpose $t_H$ exchanges
the off-diagonal blocks without transposing their contents. Define
\begin{equation}\label{eq:sigma}
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 \Sigma(A)=(J\otimes I_V)A^{t_H}(J^{-1}\otimes I_V).
\end{equation}
In block notation
$\Sigma\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)
=\left(\begin{smallmatrix}d&-b\\-c&a\end{smallmatrix}\right)$.
In particular $\Sigma^2=\id$.

\begin{definition}
A chain through $U$ is a sequence of rational invertible operators
$A_i$ indexed by an interval of integers containing zero, such that
\begin{equation}\label{eq:step}
 A_0=U,\qquad A_{i+1}=\Sigma(A_i^{-1})
\end{equation}
whenever both indices occur.
\end{definition}

The elementary relation underlying the argument is
\[
 A_i(J\otimes I_V) A_{i+1}^{t_H}=J\otimes I_V .
\]
Indeed $A_i\Sigma(A_{i+1})=I$. If $A_{rs}^{[H]}$ denotes a
horizontal block with entries in $\End(V)$, the coefficient at
horizontal output $(r,s)$ on applying $A_i*A_{i+1}$ to
$(x\otimes y-y\otimes x)\otimes z$ is
\[
 \sum_{u,k} J_{uk}(A_i)_{ru}^{[H]}
                   (A_{i+1})_{sk}^{[H]}z=J_{rs}z .
\]
Thus the alternating vector is fixed with the vertical data unchanged.
The order of the two factors in each block product is essential.

\subsection{Symmetric quotients}
For a consecutive interval $[a,b]$ of length $n$ consider the product
$A_a*\cdots*A_b$. Its horizontal space is $H^{\otimes n}$.
Multiplying the $n$ letters as commuting variables maps this space
onto $\Sym^n H$, identified with the homogeneous polynomials of degree
$n$ in $x,y$. The kernel is spanned by insertions of
$x\otimes y-y\otimes x$ at adjacent positions. Indeed, adjacent
interchanges allow every word to be sorted and the sorted words map
to distinct monomials.

Each subspace with such an insertion is invariant under all vertical
coefficients. In the full product the adjacent pair acts as the
identity on the inserted vector and $V$, and the remaining operators
leave the two positions alone. The entire kernel is therefore
invariant. Denote the invertible quotient operator by $S_{a,b}$ and
put $S_{b+1,b}=\one$ for the empty interval.

\begin{lemma}\label{lem:seq}
For $a<b$ there is an exact sequence of horizontal spaces intertwining
all vertical coefficients of the indicated operators,
\begin{equation}\label{eq:sequence}
 0\longrightarrow S_{a+2,b}
   \xrightarrow{\ \iota\ } A_a*S_{a+1,b}
   \xrightarrow{\ \mu\ } S_{a,b}\longrightarrow 0 .
\end{equation}
\end{lemma}
\begin{proof}
On the spaces $\Sym^{n-2}H$, $H\otimes\Sym^{n-1}H$ and $\Sym^n H$
the maps are
\[
 \iota(q)=x\otimes yq-y\otimes xq,\qquad
 \mu(u\otimes q)=uq .
\]
To see the intertwining property of $\iota$, lift $q$ to a tensor
word or a linear combination of words, insert the alternating vector
at the front and pass to the symmetric quotient on the last $n-1$
positions. This gives the displayed formula independently of the lift.
Before taking the quotient the first pair acts trivially on the
insertion and on the vertical output of the suffix. Passing to the
quotient therefore gives the required intertwiner. The map $\mu$ is
the further quotient to commuting words in all $n$ positions.
It is surjective. Multiplication by $y$ is injective on polynomials,
so $\iota$ is injective. Finally $\mu\iota=0$ and
$\dim\ker\mu=2n-(n+1)=n-1=\dim\Sym^{n-2}H$.
\end{proof}

\subsection{A bound from a finite chain}

\begin{theorem}\label{thm:chain}
If a chain through $U$ exists for $-r\le i\le s$ with $r\ge0$ and
$s\ge1$, then
\begin{equation}\label{eq:finite}
 \Phi(U)\ge 2-\frac{1}{s+1}-\frac{1}{r+1}.
\end{equation}
In particular a chain on all of $\Z$ implies \eqref{eq:main}.
\end{theorem}
\begin{proof}
Fix the right endpoint $s$, put $N=r+s+1$ and define
\[
 t_j=\Phi(S_{s-j+1,s}),\qquad 0\le j\le N.
\]
Thus $t_0=1$ and $0\le t_j\le j+1$ by \eqref{eq:cap}.
For $1\le j<N$ use \eqref{eq:sequence} at $a=s-j$, $b=s$.
Proposition~\ref{prop:phi} gives
\begin{equation}\label{eq:concave}
 t_{j-1}+t_{j+1}\le \Phi(A_{s-j})t_j\le 2t_j .
\end{equation}
The differences $t_j-t_{j-1}$ are nonincreasing. Equivalently the
sequence lies above its chords, since the average of an initial
segment of consecutive differences is at least the average over
the full segment. In particular $t_s\ge 1-s/N>0$. On the two
segments meeting at $s$ this yields
\[
 t_{s-1}\ge \frac{1}{s}+\frac{s-1}{s}t_s
                 \ge \frac{s}{s+1}t_s,\qquad
 t_{s+1}\ge \frac{r}{r+1}t_s+\frac{1}{r+1}t_N
                 \ge \frac{r}{r+1}t_s .
\]
In the first estimate we used $t_s\le s+1$. Insert the two estimates
in \eqref{eq:concave} at $j=s$, where $A_{s-j}=U$, and divide by $t_s$.
This gives \eqref{eq:finite}. If the chain is two-sided we may take
$r=s$ arbitrarily large. The sequences $t_j$ may change with $s$,
but $\Phi(U)$ is fixed. Hence $\Phi(U)=2$ by \eqref{eq:cap}. The
same inequality at $b=\beta$ forces \eqref{eq:main}.
\end{proof}

\begin{proof}[Proof of the Main Theorem]
A matrix over $\Z_{(p)}$ reducing to the identity has determinant a
unit. Its inverse has entries in the same ring and still reduces to
the identity. The block formula for $\Sigma$ preserves these properties.
Starting with $U$, we can therefore iterate \eqref{eq:step} forward
and $A_{i-1}=\Sigma(A_i)^{-1}$ backward indefinitely.
Theorem~\ref{thm:chain} applies. To exchange the axes draw the rows
along $f$, group the corresponding factors in this order and use
$e$ for the other direction. This uses no rotation of the functional.
For $v=2$ and $\alpha=\beta=1$ we obtain the value $4$. The class
inclusions and translation invariance recalled in
Section~\ref{sec:preflat} give the square assertion.
\end{proof}

\section{Examples and boundaries}

\begin{example}[An off-support perturbation]
In the input order $(a,b)$ and output order $(c,d)$, the tensor
$W'_2$ in \cite[Remark~7.14]{Eto} has the form
$X_2+2e_{0011}+2e_{1100}$, where $e_{a b c d}$ denotes a
coordinate tensor. Eto lists the legs in the order $(a,c,b,d)$.
Exchanging the two states at both vertical ends preserves $X_2$ and
gives $X_2+2e_{0110}+2e_{1001}$. Its matrix in lexicographic order is
\[
 U=\begin{pmatrix}
 1&0&0&0\\0&1&2&0\\0&2&1&0\\0&0&0&1
 \end{pmatrix},\qquad \det U=-3 .
\]
Reduction at two suffices, and both representatives have value $4$
on the unit square. For comparison, just the seven operators
$A_{-3},\ldots,A_3$ give $\Phi(U)\ge 3/2$ and hence the lower bound
$2+2\log(3/2)$ there.
\end{example}

\begin{example}[Invertibility alone]
For $H=V=\Q^2$ let $P(x\otimes y)=y\otimes x$. This matrix is
invertible over the integers. Its partial transpose is the rank-one
matrix $zz^{\mathrm T}$ with $z=\sum_{i=0}^1 e_i\otimes e_i$,
so the next term of \eqref{eq:step} is singular.
Geometrically $T(P)$ consists of two wires joining adjacent sites
on the square. Their total value is $2\sqrt{2}<4$.
\end{example}

The binary assumption enters in \eqref{eq:sequence}. For $h>2$ the
kernel of $H\otimes H\to\Sym^2 H$ has dimension $h(h-1)/2$, and
fixing one alternating vector no longer controls this kernel.
The proof gives no general conclusion for the square test with
$q\ge3$. It also uses translated copies, auxiliary wires and
arbitrarily large tensor powers. Equality of geometric values here
does not produce a four-site restriction of a single input copy.

\subsection*{Use of AI tools}
OpenAI Codex was used extensively in developing the mathematical
arguments, drafting and revising the text, and writing the accompanying
exact-arithmetic verification script \texttt{anc/verify.py} (Python
standard library only). Earlier drafts were first released on GitHub
(version~1.0, December~27, 2026; repository concept DOI
\href{https://doi.org/10.5281/zenodo.25680005}{10.5281/zenodo.25680005}).
No formal proof assistant was used, and no independent human peer review
is claimed.


\begin{thebibliography}{1}
\bibitem{Eto}
T.~Eto, \emph{The integers we thought we knew: Arithmetic tensor
geometry through the proofs of Alp\"oge and OpenAI},
\href{https://hexagonmath.org/abs/2612.04265}{Hexagon 2612.04265v4}
(also \href{https://arxiv.org/abs/2612.39031}{arXiv:2612.39031v1}, 2026).
\end{thebibliography}
\end{document}